\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\author{requirebuzz}
\date{}

\title{Quadratic Growth of Symmetric-Power Hyperbolicity under Expanding Isogenies}
\begin{document}\maketitle
\begin{abstract}Let $X$ be a smooth Kobayashi hyperbolic subvariety of a complex abelian variety with a fixed flat polarization. For each component of its inverse image under an isogeny, the range of hyperbolic symmetric powers grows at least quadratically with the least metric expansion. Normalizations of curves in these components satisfy a corresponding gonality bound.\end{abstract}
\section*{Statement and proof}

Fix a symmetric very ample line bundle $L$ on $A$ and its flat positive form $\omega\in c_1(L)$. For a smooth projective Kobayashi hyperbolic $X\subset A$, let $Y$ be a component of $\varphi^{-1}X$ for an isogeny $\varphi:A\to A$, and $a^2$ the least eigenvalue of $\varphi^*\omega$ relative to $\omega$. There are constants $C_X,C'_X>0$ depending only on $(X,L|_X)$ such that $\operatorname{Sym}^q Y$ is Kobayashi hyperbolic if $2C_X(q-1)<a^2$, and any integral curve in $Y$ has normalization of gonality $d$ with $2C'_X(d-1)>a^2$. For multiplication by $m$ one has $a^2=m^2$.
\par\smallskip
For a connected Riemann surface $B$ finite proper over $\mathbb C$ by $\pi$ of degree $d$, define $T_f(r)=d^{-1}\int_1^r(\int_{|\pi|<t} f^*\omega)\,dt/t$ for $f:B\to A$. Changing the Chern form alters this characteristic by $O(1)$ by Jensen's formula and a bounded global difference potential. The exhaustion $|\pi|$ is parabolic. For regular $t$, Riemann--Hurwitz on the disk preimage, even if disconnected, gives $\chi=d-\sum_{|\pi(b)|<t}(e_b-1)$. Thus the normalized negative integrated Euler characteristic is $N_{\rm Ram(\pi)}(r)-\log r+O(1)$. Brotbek--Brunebarbe Theorem 6.2(2) with empty divisor gives $T_g\le C_XN_{\rm Ram(\pi)}+O(\log r)$ for nonconstant $g:B\to X$ outside a set of finite Lebesgue measure. The compact hyperbolic manifold $X$ has its infinitesimal Kobayashi metric uniformly bounded below by a smooth Hermitian metric, verifying the embedding hypothesis. The constant is uniform in $B,\pi,g$.
Garc\'ia-Fritz--Pasten Theorem 2.1 gives $N_{\rm Ram(\pi)}\le2(d-1)T_f+O(1)$ for $f:B\to Y\subset A$ injective on generic fibers. Apply this to $f$, not necessarily to $g=\varphi f$, in which branches can coalesce. Flat comparison gives $T_g\ge a^2T_f$.
\par\smallskip
If $\operatorname{Sym}^qY$ has a nonconstant entire curve, Garc\'ia-Fritz--Pasten Proposition 1.4 and the reduction in their Section 1.4 give such a nonconstant $f$ with $d\le q$. Pull back $\pi$ by $\exp:\mathbb C\to\mathbb C^*$. This base change is smooth, finite and proper, with finitely many connected components $B_j$ of degrees $d_j\le d$ over $\mathbb C$. The projection to $B$ is locally biholomorphic, so each induced $f_j$ is nonconstant and the generic-fiber injectivity persists. Take a small disk $U\subset\mathbb C^*$ of regular values with a single logarithm branch and one sheet of energy $E>0$. At least $ct$ disjoint translates of this branch by $2\pi i\mathbb Z$ lie in the disk of radius $t$ for large $t$, each with total energy at least $E$ over the components. Integrating over $r/2\le t\le r$ shows $\sum_j d_jT_{f_j}(r)\ge c'r$. But each $(a^2-2C_X(d_j-1))T_{f_j}(r)$ is $O_j(\log r)$ outside a set of finite measure. Their finite union cannot obstruct arbitrarily large $r$. When all coefficients are positive this contradicts the energy bound. Brody's compact-space criterion gives Kobayashi hyperbolicity.
\par\smallskip
For gonality, write $f:D\to Z\subset Y$ for the normalization and $\pi:D\to\mathbb P^1$ for a gonality map of degree $d$. Set $e=\deg f^*L>0$. A general linear projection of the embedded curve $Z$ to a projective line has center disjoint from $Z$ and separates the $d$ points in a suitable regular fiber of $\pi$. It has degree $e$; together with $\pi$ it gives a birational map to a bidegree-$(d,e)$ curve in $\mathbb P^1\times\mathbb P^1$, up to swapping factors. Hence $g(D)\le(d-1)(e-1)$. Brotbek--Brunebarbe Theorem 6.2(1) and flat metric comparison give
\[
 a^2 e\le\deg(\varphi f)^*L\le C'_X(2g(D)-2)
 \le C'_X\big(2(d-1)e-2d\big).
\]
This proves the strict bound. No complete-intersection or cotangent-positivity assumption is imposed; Garc\'ia-Fritz--Pasten Theorem 1.9 covers certain complete intersections by a different criterion.
\par\medskip
N. Garc\'ia-Fritz and H. Pasten, \emph{Algebroid maps and hyperbolicity of symmetric powers}, arXiv:2406.00835v1.
\par
D. Brotbek and Y. Brunebarbe, \emph{Arakelov--Nevanlinna inequalities for variations of Hodge structures and applications}, arXiv:2007.12957v1.
\par\medskip\noindent AI tools used: ChatGPT.
\end{document}